\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathrsfs,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!70!black,citecolor=green!50!black,urlcolor=blue!70!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newtheorem{problem}[theorem]{Problem}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\bbS}{\mathbb{S}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\Pic}{\mathrm{Pic}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Sp}{\mathcal{S}\mathrm{p}}

\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.5\linespacing\@plus.7\linespacing}{.5\linespacing}%
  {\normalfont\bfseries}}
\makeatother

\title[Fractional Suspensions and Picard Spectra]{Homotopical and Strict Fractional Suspensions: Picard Spectra, Obstructions, and the Height-One Case}

\author{Yuri Ximenes Lecca}
\thanks{Formerly publishing as Yuri Ximenes Martins.}
\address{Lemma Group, Brazil}
\email{ximenesyuri@gmx.ie}

\author{Willian Goulart Gomes Velasco}
\address{UTFPR, Curitiba, Brazil}
\email{willianvelasco@utfpr.edu.br}


\begin{document}

\begin{abstract}
These notes give a guided expository account of fractional suspensions of the
integer grading of a stable symmetric monoidal infinity-category. The
homotopical notion is an E-infinity map from the singular complex of a
topological abelian group to the Picard infinity-groupoid; it is
distinguished from the strict topological variant used for profinite
component groups. By the recognition principle, the space of homotopical
fractional suspensions is equivalent to the mapping space from the associated
connective spectrum to the Picard spectrum. This reduces the formal
classification to stable homotopy theory and yields the no-go theorem for
contractible groups. For the stable homotopy category we discuss the non-split
degree fiber sequence and its obstruction and twist spaces. We also treat
strict profinite degrees, the K(1)-local Picard group at odd primes, and
Adams fibers on p-complete complex K-theory. For p greater than 2, the
height-one identification of the p-adic unit group with the full even Picard
subgroup is stated with its precise normalization, distinguishing this
subgroup, the kernel of local degree, and the ordinary even suspensions.
Standard inputs are cited as such; the remaining open problems are separated
from the computations carried out here.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The question and the main problem}

Stable homotopy theory is graded by the integers \cite{MartinsCGM}: the
sphere spectrum $\bbS$
admits suspensions $S^n=\Sigma^n\bbS$ for $n\in\Z$, with
$S^m\wedge S^n\simeq S^{m+n}$ and
$\pi_n(X)=[S^n,X]_{\Sp}$.  Informally, one would like to extend this grading
to a topological abelian group $G$: do there exist ``fractional spheres''
$S^g$ for $g\in G$ such that $S^g\wedge S^h\simeq S^{g+h}$, varying
continuously in $g$?  The present expository paper studies the coherently
commutative version of this question.  A \emph{homotopical
$G$-fractional suspension} on a stable symmetric monoidal category $\cC$ is
an $E_\infty$-map
\[
\Sigma^{(-)}\colon \operatorname{Sing}G\longrightarrow \Pic(\cC)
\]
into the Picard $\infty$-groupoid of $\cC$; see
Definition~\ref{def:frac-susp}.  Continuity here is homotopical continuity:
it depends only on the weak homotopy type of $G$.  In the profinite setting
we use a separate \emph{strict} notion, namely a continuous group
homomorphism into a profinite component group; this is not the same as a
homotopical fractional suspension, and the two notions are compared in
\S\ref{sec:profinite}.

The central problem addressed in the paper can now be stated precisely.

\begin{problem}[Main problem: classification of fractional suspensions]
\label{prob:main}
Let $G$ be a topological abelian group and let $\cC$ be a stable symmetric
monoidal $\infty$-category.  Classify the homotopical $G$-fractional
suspensions on $\cC$, that is, describe the space
\[
\Map_{E_\infty}\bigl(\operatorname{Sing}G,\Pic(\cC)\bigr)
\]
and its obstruction theory.  For the specific categories $\cC=\Sp$ and
$\cC=\Sp_{K(1)}$ at an odd prime $p$, this means:
\begin{enumerate}
\item[(a)] determine which degree homomorphisms
$\pi_0^{\mathrm{path}}(G)\to\pi_0\Pic(\cC)$ lift to homotopical
$G$-fractional suspensions, and compute the obstruction;
\item[(b)] over a liftable degree class, describe the space of lifts
(the \emph{twist space}) and its set of path components;
\item[(c)] for a profinitely completed component group, compare the
homotopical classification with the strict classification by continuous
homomorphisms $G\to\pi_0\Pic(\cC)$, and identify where the two answers
differ.
\end{enumerate}
\end{problem}

The formal answer is governed not only by the Picard group
$\pi_0\Pic(\cC)$ but by the full Picard space $\Pic(\cC)$ and its associated
Picard spectrum $\mathrm{pic}(\cC)$.  The recognition principle identifies
homotopical fractional suspensions with maps of spectra
\[
\Map_{\Sp}\bigl(\Sigma^\infty\operatorname{Sing}G,\mathrm{pic}(\cC)\bigr).
\]
Thus the Picard group controls the possible degrees, while the higher
homotopy of the Picard spectrum controls obstruction and twist data.  The
main body of the paper unfolds this formal reduction, treats the stable
homotopy category and the strict profinite variant, and then discusses the
height-one Adams-fiber computation and its relation to the Picard group.

\subsection{What is standard, what is elementary, and what is new}

The paper is expository.  The recognition principle, the Picard-space
formalism, the $K(1)$-local Picard group of Hopkins--Mahowald--Sadofsky and
Strickland, the stable stems, and the height-one comparison isomorphism are
standard inputs, cited where they are used.  The aspects that are new to
this exposition are organizational and expository rather than new general
classification theorems:
\begin{itemize}
\item the explicit formulation of the main problem
(Problem~\ref{prob:main}) and the separation of its degree, obstruction,
twist, and strict-profinite parts;
\item the careful comparison between homotopical fractional suspensions and
strict continuous degrees, together with complete elementary proofs of the
formal consequences, such as non-splitting of the degree sequence and the
strict degree criteria;
\item the detailed long-exact-sequence computation of the Adams fibers
$F(u)$ and the explicit normalization of the height-one identification
$\Z_p^\times\cong\Pic_{\mathrm{ev}}$;
\item the collection of genuine open problems in Section~\ref{sec:open},
after a check of the available literature, with known special cases and
partial results indicated there.
\end{itemize}
In particular, we do not claim a computation of the global or $K(1)$-local
twist mapping spaces for general groups or of coherent continuous families
of representatives.

\subsection{Organization of the paper}

Section~\ref{sec:prelim} introduces, in a deliberately slow pace, the few
objects and tools needed later: topological abelian groups, stable
$\infty$-categories, grouplike $E_\infty$ spaces, the recognition principle,
Picard spaces and spectra, and profinite completions.  Section~\ref{sec:spectral}
gives the precise definition of a homotopical fractional suspension, proves
the reduction to a mapping space of Picard spectra, and records the no-go
theorem for contractible groups.  Section~\ref{sec:Sp} specializes to
$\Sp$ and describes the degree, obstruction and twist sequences.
Section~\ref{sec:profinite} treats the strict profinite variant and the
$K(1)$-local Picard group at odd primes.  Section~\ref{sec:stable-stems}
records the low-degree homotopy of $\mathrm{pic}(\Sp)$ that enters the first
Postnikov layers of the twist problem.  Section~\ref{sec:adams} develops the
height-one Adams-fiber computation and gives the precise normalization of
the identification $\Z_p^\times\cong\Pic_{\mathrm{ev}}$.
Section~\ref{sec:open} lists the remaining open problems, and
Section~\ref{sec:conclusion} summarizes what is and is not known about the
main problem.

\section{Preliminaries}\label{sec:prelim}

This section introduces the vocabulary used throughout the paper.  It is
written as a reader-friendly guide rather than a complete development of
stable $\infty$-category theory.

The three objects to keep in mind are: (i) a topological abelian group
$G$, entering through its singular complex $\operatorname{Sing}G$;
(ii) the Picard $\infty$-groupoid $\Pic(\cC)$ of a stable symmetric
monoidal category $\cC$; and (iii) the associated Picard spectrum
$\mathrm{pic}(\cC)$.  The recognition principle is the bridge between
(i)--(ii) and (iii), and it is what turns the main problem
(Problem~\ref{prob:main}) into a problem in stable homotopy theory.

The last subsection prepares the strict profinite topology needed in
Section~\ref{sec:profinite}.  A reader already familiar with this material
may pass directly to Section~\ref{sec:spectral}.

\subsection{Topological abelian groups and singular complexes}

The basic input for a fractional suspension is a topological abelian group
$G$.  Its \emph{singular complex} $\operatorname{Sing}G$ is the simplicial
set whose $m$-simplices are the continuous maps $\Delta^m\to G$, where
$\Delta^m$ is the standard $m$-simplex.  Its geometric realization is
homotopy equivalent to the underlying space of $G$, so $\operatorname{Sing}G$
records the homotopy type of $G$ rather than its point-set topology.

We write $\pi_0(X)$ for the set of path components of a space $X$.  A space
is \emph{contractible} if it is homotopy equivalent to a point.  The set
$\pi_0\operatorname{Sing}G$ is the group of path components of $G$, and we
denote it by
\[
\pi_0^{\mathrm{path}}(G):=\pi_0\operatorname{Sing}G.
\]
When the topology itself matters, $G^\circ$ denotes the connected component
of the identity and $\pi_0^{\mathrm{top}}(G):=G/G^\circ$ the quotient
topological group.

Because addition in $G$ is continuous and commutative, it makes
$\operatorname{Sing}G$ a commutative monoid in spaces.  Since every element
of $G$ has an additive inverse, this monoid is grouplike: its set of path
components is a group.  Thus $\operatorname{Sing}G$ is the basic example of
a grouplike $E_\infty$ space, a notion recalled below.  For a locally path-connected group, path components and connected
components agree, so $\pi_0^{\mathrm{path}}(G)=\pi_0^{\mathrm{top}}(G)$ is
discrete.

Typical examples are the following.  For a discrete abelian group $A$, the
space $\operatorname{Sing}A\simeq A$ is discrete.  The additive group $\R$
is contractible.  The circle group
$T=S^1_{\mathrm{top}}$ (the notation distinguishes it from the sphere
spectrum $S^1$ below) is connected with $\pi_1(T)\cong\Z$.

\subsection{\texorpdfstring{$\infty$}{Infinity}-categories: a brief recollection}

An \emph{$\infty$-category} is a homotopy-coherent enhancement of a
category: morphisms compose only up to coherent homotopy, and the
morphisms between two objects form a space rather than a set.

In the model of \cite{Lurie}, an $\infty$-category is a simplicial set
satisfying the inner horn filling condition (a weak Kan complex).  Recall
that a simplicial set is a sequence of sets $X_0,X_1,\dots$ equipped with
face and degeneracy maps satisfying the simplicial identities; the
standard $m$-simplex $\Delta^m$ is the basic example.  The vertices of an
$\infty$-category are its objects, its edges are its morphisms, its
$2$-simplices witness composition, and its higher simplices witness the
coherences among compositions.

For objects $X,Y$ of an $\infty$-category $\cC$, we write
$\Map_{\cC}(X,Y)$ for the \emph{mapping space}; its set of path components
$\pi_0\Map_{\cC}(X,Y)$ is the set of morphisms from $X$ to $Y$ up to
homotopy.  An \emph{equivalence} in $\cC$ is a morphism that is invertible
up to homotopy.  The space of self-equivalences of an object $X$ is denoted
$\Aut(X)$.

An $\infty$-groupoid, or equivalently a space (homotopy type), is an
$\infty$-category in which every morphism is an equivalence; it is modeled
by a Kan complex.  For a based space $(Y,y)$, its homotopy groups are
\[
\pi_n(Y,y)=\pi_0\Map_{\mathrm{Spaces}_*}\bigl((S^n,*),(Y,y)\bigr)
\qquad(n\ge0),
\]
where $S^n$ is the standard $n$-sphere based at a point; thus $\pi_0(Y)$ is
the set of path components.

Ordinary categories and topological spaces are the basic examples, and
limits, colimits, functors, adjunctions and Yoneda lemmas have
homotopy-coherent analogues in this setting.

If $f\colon E\to B$ is a map, a \emph{section} of $f$ is a map
$s\colon B\to E$ with $f\circ s\simeq\mathrm{id}_B$.  In this paper we
use mapping spaces in $\infty$-categories, equivalences, limits and
colimits, fiber sequences and torsors; for a complete treatment of
$\infty$-categories we refer to \cite{Lurie}.

A \emph{$G$-torsor} is a nonempty set with a free and transitive action of
a group $G$; after choosing a point, it is identified with $G$ acting on
itself by translation.

\subsection{Stable symmetric monoidal categories and spectra}

A pointed $\infty$-category is one equipped with a zero object, meaning an
object that is both initial and terminal.  A \emph{stable $\infty$-category}
is a pointed $\infty$-category with finite limits and finite colimits in
which suspension $\Sigma$ and loop $\Omega$ are inverse equivalences;
equivalently, pushout squares and pullback squares coincide.

In a stable $\infty$-category, the homotopy fiber of a map $f\colon X\to Y$
is the pullback of $0\to Y$ along $f$, and the homotopy cofiber is the
pushout of $X\to Y$ along $X\to0$.  A sequence $F\to E\to B$ exhibiting
$F$ as the homotopy fiber of $E\to B$ is called a \emph{fiber sequence}.
The homotopy category $h\cC$, with the same objects and
$\Hom_{h\cC}(X,Y)=\pi_0\Map_{\cC}(X,Y)$, is triangulated: fiber and
cofiber sequences give rise to distinguished triangles.

The examples used in this paper are the $\infty$-category $\Sp$ of
spectra, its $K(1)$-localization $\Sp_{K(1)}$, and module categories over
ring spectra.  We now recall the first two.

Intuitively, a spectrum is the stable-homotopy analogue of a chain complex
of abelian groups \cite{MartinsCGM}: rather than computing homotopy in a single degree, it
has homotopy groups in all integer degrees.  A \emph{based space} (or
pointed space) is a space $X$ together with a chosen basepoint
$*\in X$.  Its suspension is
\[
\Sigma X=(X\times[0,1])/\bigl(X\times\{0,1\}\cup\{*\}\times[0,1]\bigr),
\]
and its loop space is $\Omega X=\Map_{\mathrm{Spaces}_*}(S^1,*;X,*)$.  In a
classical model, a spectrum $X$ is a sequence of based spaces
$(X_0,X_1,\dots)$ equipped with structure maps $\Sigma X_n\to X_{n+1}$
(or, in an $\Omega$-spectrum model, equivalences $X_n\simeq\Omega X_{n+1}$).

Its $n$-th homotopy group is
\[
\pi_n(X)=\operatorname*{colim}_k\pi_{n+k}(X_k).
\]

In the $\infty$-categorical formulation used here, $\Sp$ is the
stabilization of the $\infty$-category of based spaces: it is the universal
stable $\infty$-category receiving a suspension-preserving functor from
based spaces.  For $n\ge0$, let $S^n$ denote the standard $n$-sphere as a
based space.  Thus $S^0=\{0,1\}$ with one of its two points as basepoint
is the $0$-sphere, a point together with a disjoint basepoint (a ``pointed
point''), and $S^1$ is the circle.  The suspension spectrum of a based
space $X$ is denoted $\Sigma^\infty X$; the functor $\Sigma^\infty$ is left
adjoint to the infinite loop space functor
$\Omega^\infty\colon\Sp\to\mathrm{Spaces}_*$.

The \emph{sphere spectrum} is
\[
\bbS=\Sigma^\infty S^0.
\]
Its suspensions are written $S^n=\Sigma^n\bbS$.  By standard abuse of
notation, the same symbol $S^n$ denotes both the geometric sphere and its
suspension spectrum; the context distinguishes them.  We write
$T=S^1_{\mathrm{top}}$ for the circle group to avoid confusion with the
sphere spectrum $S^1$.

A spectrum $X$ is \emph{connective} if $\pi_n(X)=0$ for $n<0$.  For an
abelian group $A$, the Eilenberg--Mac Lane spectrum $HA$ is the spectrum
representing ordinary cohomology with coefficients in $A$.  Every spectrum
admits a \emph{Postnikov tower}, whose successive fibers are Eilenberg--Mac
Lane spectra; the attaching data between successive layers are called
$k$-invariants.

Fix a prime $p$.  Morava $K$-theory $K(1)$ is the height-one periodic
complex-oriented cohomology theory.  The $K(1)$-localization
$\Sp_{K(1)}$ is obtained from $\Sp$ by inverting the maps that become
equivalences after smashing with $K(1)$; it is again a stable symmetric
monoidal $\infty$-category.

A \emph{symmetric monoidal $\infty$-category} consists of a tensor product
functor $\otimes\colon\cC\times\cC\to\cC$, a unit object $\mathbf 1$, and
coherent associativity, commutativity and unitality data.  The
commutativity datum includes a symmetry (or braiding)
$\tau_{X,Y}\colon X\otimes Y\to Y\otimes X$ for all objects $X,Y$.  A
\emph{stable symmetric monoidal $\infty$-category} is a stable
$\infty$-category whose tensor product is exact in each variable; here
exactness means that $\otimes$ preserves finite limits and colimits in
each variable.

The main example is $\Sp$ with the smash product $\wedge$ and unit the
sphere spectrum $\bbS$.  For based spaces $X,Y$, their smash product is
$X\wedge Y=(X\times Y)/(X\times\{*\}\cup\{*\}\times Y)$, and the smash
product of spectra extends this operation to a symmetric monoidal structure
on $\Sp$.  Throughout the paper, ``stable symmetric monoidal category''
means a stable symmetric monoidal $\infty$-category in the sense of
\cite{Lurie}; its homotopy category is used only when explicitly
indicated.

For spectra $X,Y$, we write
$[X,Y]_{\Sp}=\pi_0\Map_{\Sp}(X,Y)$ and
$\pi_n(X)=[S^n,X]_{\Sp}=\pi_0\Map_{\Sp}(S^n,X)$, where $S^n=\Sigma^n\bbS$.

An object $X$ of a symmetric monoidal category is \emph{invertible} if
there exists an object $Y$ with $X\otimes Y\simeq\mathbf 1$.  The
invertible objects and their equivalences organize themselves into the
Picard $\infty$-groupoid, introduced below.  In $\Sp$ the invertible
objects are precisely the suspensions $S^n$ of the sphere spectrum, but a
stable category can have many more invertible objects, and this is exactly
what makes fractional gradings interesting.

\subsection{Grouplike \texorpdfstring{$E_\infty$}{E-infinity} spaces and the recognition principle}

An $E_\infty$ space is a space equipped with a multiplication that is
commutative, associative and unital only up to coherent homotopy; in
other words, it is a commutative monoid object in the $\infty$-category
of spaces.  An $E_\infty$-map is a map of spaces preserving all this
multiplicative structure up to coherent homotopy.

Such a space is \emph{grouplike} if its component set $\pi_0$ is a group,
equivalently if every element has a multiplicative inverse up to homotopy.
This is the homotopy-coherent analogue of saying that a monoid is a
group.

A topological abelian group $G$ gives a grouplike $E_\infty$ space through
$\operatorname{Sing}G$, with addition as multiplication.  A homomorphism
of topological abelian groups induces an $E_\infty$-map
$\operatorname{Sing}G\to\operatorname{Sing}H$.

\begin{theorem}[Recognition principle]\label{thm:recognition}
The functor $\Omega^\infty$ induces an equivalence between the
$\infty$-category of connective spectra and the $\infty$-category of
grouplike $E_\infty$ spaces.  Its inverse is written $\Sigma^\infty$.
\end{theorem}

\begin{proof}
See \cite[\S5.2.6]{Lurie}; the classical statement is due to
\cite{May,BoardmanVogt}.
\end{proof}

Thus grouplike $E_\infty$ spaces are equivalently \emph{infinite loop
spaces}, meaning spaces of the form $\Omega^\infty X$ for a spectrum $X$.
For a grouplike $E_\infty$ space $X$ we write $BX$ for its classifying
space (or delooping), characterized by $\Omega BX\simeq X$.

For a topological abelian group $G$, the associated connective spectrum is
denoted $\Sigma^\infty\operatorname{Sing}G$.  A word of warning is in
order: this is \emph{not} the ordinary suspension spectrum of the
underlying based space of $G$.  For instance, for the circle group
$T=K(\Z,1)$ the spectrum is $\Sigma H\Z$, whereas the ordinary suspension
spectrum of the based space $S^1$ is $\Sigma\bbS$.

For a discrete abelian group $A$ the associated spectrum is the
Eilenberg--Mac Lane spectrum $HA$, and for a contractible group such as
$\R$ it is the zero spectrum.  This difference reflects the fact that
$\Sigma^\infty$ in the recognition
principle remembers the group structure, not just the underlying space.

Just as an $E_\infty$ space is a commutative monoid in spaces, an
\emph{$E_\infty$ ring spectrum} (or simply an $E_\infty$ ring) is a
commutative monoid object in $\Sp$ with respect to the smash product.  It
is a spectrum $R$ equipped with a multiplication
$\mu\colon R\wedge R\to R$ and a unit map $\bbS\to R$ satisfying
associativity, commutativity and unitality up to coherent homotopy.  An
$E_\infty$-map of $E_\infty$ rings is a map of spectra that preserves
multiplication and unit coherently.

Examples of $E_\infty$ rings are the sphere spectrum $\bbS$ itself, the
Eilenberg--Mac Lane spectrum $HR$ of a commutative ring $R$, and the
$K(1)$-local sphere spectrum $S^0_{K(1)}$, that is, the $K(1)$-localization
of $\bbS$.  Another example used in \S\ref{sec:adams} is the $p$-complete
complex topological $K$-theory spectrum $K_p$, where the subscript $p$
denotes $p$-adic completion.  For an $E_\infty$ ring $R$, the category of
$R$-module spectra is a stable symmetric monoidal $\infty$-category.

Given an $E_\infty$ ring $R$, its \emph{group of units} $\GL_1(R)$ is the
union of the components of the infinite loop space $\Omega^\infty R$
indexed by the units of the ring $\pi_0(R)$; it is a grouplike
$E_\infty$ space under multiplication.

By the recognition principle it corresponds to a connective spectrum
$\mathrm{gl}_1(R)$, characterized by
\[
\Omega^\infty\mathrm{gl}_1(R)\simeq \GL_1(R),\qquad
\pi_0(\mathrm{gl}_1(R))\cong(\pi_0R)^\times,
\]
and $\pi_n(\mathrm{gl}_1(R))\cong\pi_n(R)$ for $n\ge1$.  The spectrum
$\mathrm{gl}_1(R)$ and its space of units appear in the twist and
Postnikov computations of Sections~\ref{sec:Sp} and~\ref{sec:profinite}.

\subsection{The Picard space and Picard spectrum}

\begin{definition}\label{def:picard}
Let $\cC$ be a stable symmetric monoidal $\infty$-category, and let
$\cC^\simeq$ denote its maximal sub-$\infty$-groupoid: the $\infty$-groupoid
obtained by keeping all objects of $\cC$ and only the equivalences between
them.  The \emph{Picard $\infty$-groupoid} $\Pic(\cC)$ is the full
sub-$\infty$-groupoid of $\cC^\simeq$ spanned by the invertible objects.
Its group of components $\pi_0\Pic(\cC)$ is an abelian group under
$\otimes$.
\end{definition}

The group operation on the Picard group $\pi_0\Pic(\cC)$ is written
additively, by tensor product.  By contrast, the group $\Z_p^\times$ of
$p$-adic units is written multiplicatively; here
$\Z_p=\varprojlim_k\Z/p^k\Z$ is the additive group of $p$-adic integers.

To keep the Picard space and the Picard group distinct, group-level
assertions are written using $\pi_0\Pic(\mathcal C)$.  For $p>2$, the
symbols $\Pic_{\mathrm{ev}}$ and $\Pic_{\deg0}$ below always denote
subgroups of $\pi_0\Pic(\Sp_{K(1)})$: respectively the index-two subgroup
of even-degree objects and the kernel of the $K(1)$-local degree map.
These subgroups are defined precisely in \S\ref{sec:adams}.

\begin{lemma}\label{lem:picard-loop}
$\Pic(\cC)$ is an infinite loop space and $\pi_0\Pic(\cC)$ is abelian.
\end{lemma}

\begin{proof}
The tensor product makes $\Pic(\cC)$ a grouplike $E_\infty$ space.  By the
recognition principle it is an infinite loop space, so its component group
is abelian.
\end{proof}

\begin{definition}\label{def:pic-spectrum}
The \emph{Picard spectrum} $\mathrm{pic}(\cC)$ is the connective spectrum
associated with the grouplike $E_\infty$ space $\Pic(\cC)$ by the
recognition principle.  Thus
\[
\Omega^\infty\mathrm{pic}(\cC)\simeq\Pic(\cC)
\qquad\text{and}\qquad
\pi_n(\mathrm{pic}(\cC))\cong\pi_n(\Pic(\cC))
\quad(n\ge0).
\]
\end{definition}

Thus the single group $\pi_0\Pic(\cC)$ records just the possible degrees,
while the higher homotopy groups $\pi_n\Pic(\cC)$ for $n>0$ encode the
coherence data and obstructions that appear when one tries to realize
those degrees by an actual fractional suspension.

Passing from the Picard space $\Pic(\cC)$ to the Picard spectrum
$\mathrm{pic}(\cC)$ lets one use stable homotopy theory to compute those
groups and, more generally, the mapping spaces that classify fractional
suspensions.

\subsection{Profinite completions and a lemma on closed subgroups}

The strict variant of the problem in Section~\ref{sec:profinite} uses
profinite groups.  The idea behind the definitions below is simple: a
profinite group is built out of finite quotients, and the profinite
completion $\widehat G$ collects all continuous maps from $G$ to finite
groups.

\begin{definition}\label{def:profinite}
A Hausdorff topological abelian group is \emph{profinite} if it is an
inverse limit of finite abelian groups, equivalently a compact totally
disconnected Hausdorff topological abelian group.  It is \emph{procyclic}
if it is an inverse limit of finite cyclic groups.  The \emph{profinite
completion} $\widehat G$ of a Hausdorff topological abelian group $G$ is
the inverse limit of the finite quotients $G/U$, where $U$ runs over the
open subgroups of finite index.
\end{definition}

For example, a finite abelian group is profinite, and the $p$-adic
integers $\Z_p=\varprojlim_k\Z/p^k\Z$ form a procyclic profinite group.  A
connected group such as $T$ has no nontrivial finite quotients, so its
profinite completion is trivial.

\begin{lemma}\label{lem:profinite-factor}
Let $G$ be a Hausdorff topological abelian group and let $P$ be a profinite
abelian group.  Every continuous homomorphism $G\to P$ factors uniquely
through the canonical map $G\to\widehat G$.
\end{lemma}

\begin{proof}
The preimages of open subgroups of $P$ are open subgroups of finite index
in $G$.  The induced compatible maps from the corresponding finite
quotients of $G$ therefore define a continuous homomorphism
$\widehat G\to P$ extending the given map on $G$.  (The canonical map
$G\to\widehat G$ need not be injective for an arbitrary Hausdorff
topological group, but its image is dense in the inverse-limit topology.)

Uniqueness follows because the image of $G$ is dense in $\widehat G$ and
$P$ is Hausdorff.
\end{proof}

Lemma~\ref{lem:profinite-factor} says that continuous homomorphisms into
profinite groups depend only on the profinite completion.  This is exactly
the reduction that will turn strict fractional suspensions into
homomorphisms from $\widehat G$ in Proposition~\ref{prop:profinite-Pic}.

\begin{lemma}\label{lem:closed-subgroup}
Let $p$ be an odd prime and put $M=2p-2$, so $\gcd(p,M)=1$.  Then
\[
\varprojlim_k\Z/(p^kM)\cong\Z_p\times\Z/M
\]
as profinite groups.  Every closed subgroup of $\Z_p\times\Z/M$ has the
form
\[
H_p\times d\Z/M,
\]
where $d\mid M$ and either $H_p=0$ or $H_p=p^a\Z_p$ for some $a\ge0$.
Moreover, the image of every continuous homomorphism from a profinite
abelian group into $\Z_p\times\Z/M$ is a closed subgroup of this form.
\end{lemma}

\begin{proof}
The first isomorphism is the Chinese remainder theorem; the map over $k$
is compatible with the projections.  Let $H\le\Z_p\times\Z/M$ be closed,
with projections $H_p$ and $H_M$.  The group $H_p$ is a closed subgroup of
$\Z_p$, hence is $0$ or $p^a\Z_p$; the group $H_M$ is a subgroup of the
finite cyclic group $\Z/M$.

For any $(x,y)\in H$, multiplication by $M$ gives $(Mx,0)\in H$.  Since
$H_p$ is a closed subgroup of $\Z_p$, it is stable under multiplication by
units of $\Z_p$; as $M$ is such a unit, as $x$ ranges over $H_p$ the
element $Mx$ ranges over all of $H_p$, so $H_p\times0\subseteq H$.
Subtracting this part shows $H=H_p\times H_M$, and $H_M=d\Z/M$ for some
$d\mid M$.

The last assertion follows since the image of a compact group in a
Hausdorff group is compact, hence closed.
\end{proof}

\section{Spectral reduction and the no-go theorem}\label{sec:spectral}

This section gives the precise definition of a homotopical fractional
suspension and proves the formal reduction that underlies everything that
follows: the space of fractional suspensions is a mapping space between
connective spectra.  This addresses the formal part of
Problem~\ref{prob:main}, translating the topological and $E_\infty$
formulation into stable homotopy theory.  We then deduce the no-go theorem
for contractible groups, which is the first constraint on which groups can
carry nontrivial fractional suspensions, and discuss the example of the
circle group to show that connectedness alone is not an obstruction.

\begin{definition}\label{def:frac-susp}
Let $G$ be a topological abelian group and $\cC$ a stable symmetric
monoidal category.  A \emph{homotopical $G$-fractional suspension} on
$\cC$ is an $E_\infty$-map
\[
\Sigma^{(-)}\colon \operatorname{Sing}G\longrightarrow\Pic(\cC).
\]
Since $E_\infty$-maps preserve the unit, the identity element of $G$ maps
to the unit component of $\Pic(\cC)$.  The basepoint of
$\operatorname{Sing}G$ in its group-like structure is the singular
simplex at the identity element, while the underlying space has one
component for each path component of $G$.  We use the notation
$\pi_0^{\mathrm{path}}(G)$ and $\pi_0^{\mathrm{top}}(G)$ introduced in
\S\ref{sec:prelim}.
\end{definition}

\begin{remark}\label{rem:not-mere-monoidal}
An $E_\infty$-map is more restrictive than a merely monoidal family.  For
example, the ordinary assignment $n\mapsto S^n$ from the discrete group
$\Z$ is not an $E_\infty$-map: in $\Sp$ the braiding on
$\Sigma S^0\wedge\Sigma S^0$ is multiplication by $-1$, whereas the
symmetry of the discrete group $\Z$ is trivial.  Thus the classical
integer grading is not itself an instance of Definition~\ref{def:frac-susp}.
\end{remark}

\begin{theorem}\label{thm:spectral}
Let $G$ be a topological abelian group and let $\cC$ be a stable symmetric
monoidal $\infty$-category.  There is an equivalence of $\infty$-groupoids
\[
\Map_{E_\infty}\bigl(\operatorname{Sing}G,\Pic(\cC)\bigr)
\simeq
\Map_{\Sp}\bigl(\Sigma^\infty\operatorname{Sing}G,\mathrm{pic}(\cC)\bigr).
\]
\end{theorem}

\begin{proof}
Write $G'=\operatorname{Sing}G$.  By Definition~\ref{def:pic-spectrum},
$\Pic(\cC)=\Omega^\infty\mathrm{pic}(\cC)$.  The recognition adjunction
$\Sigma^\infty\dashv\Omega^\infty$ of Theorem~\ref{thm:recognition}
gives
\[
\Map_{E_\infty}(G',\Omega^\infty E)\simeq\Map_{\Sp}(\Sigma^\infty G',E)
\]
for every connective spectrum $E$.  Take $E=\mathrm{pic}(\cC)$.
\end{proof}

\begin{corollary}[No-go]\label{cor:nogo}
If $G$ is contractible, every homotopical $G$-fractional suspension on
every stable category is trivial.
\end{corollary}

\begin{proof}
A contractible grouplike $E_\infty$ space is equivalent to the terminal
object, hence corresponds under recognition to the zero spectrum.  The
mapping space $\Map_{\Sp}(0,\mathrm{pic}(\cC))$ is contractible.
\end{proof}

\begin{corollary}\label{cor:no-real}
There is no nontrivial homotopical $\R$-fractional suspension on any
stable category.
\end{corollary}

\begin{proof}
The additive group $\R$ is contractible; apply Corollary~\ref{cor:nogo}.
\end{proof}

\begin{remark}\label{rem:connected}
Contractibility, not connectedness, is the relevant hypothesis.  A
connected group such as $T=S^1_{\mathrm{top}}$ is not ruled out from
carrying nontrivial higher-coherence data even when all degrees vanish;
its associated Picard mapping space is discussed in
Example~\ref{ex:T}.
\end{remark}

\section{The stable homotopy category}\label{sec:Sp}

In this section we specialize the spectral reduction of
Section~\ref{sec:spectral} to the stable homotopy category $\Sp$.  We
compute the fiber sequence relating $\mathrm{pic}(\Sp)$ to the Picard group
$\Z$ and the units of the sphere spectrum, prove that it does not split,
and extract the obstruction and twist sequences that answer parts (a) and
(b) of Problem~\ref{prob:main} for $\Sp$.  The section closes with explicit
computations for discrete groups and tori, which illustrate the general
formalism and isolate the mapping spaces that remain difficult to compute.

\begin{theorem}\label{thm:Sp}
There are fiber sequences of $E_\infty$-spaces and of spectra
\[
B\GL_1(\bbS)\longrightarrow \Pic(\Sp)\xrightarrow{\deg}\Z,
\qquad
\Sigma\mathrm{gl}_1(\bbS)\longrightarrow \mathrm{pic}(\Sp)\longrightarrow H\Z.
\]
Neither sequence splits as a sequence of $E_\infty$-spaces or of spectra.
\end{theorem}

\begin{proof}
The degree map $\deg\colon\Pic(\Sp)\to\Z$ induces the suspension degree
on components.  Its fiber over $0$ is the component of the unit sphere
$\bbS$, which is $B\Aut(\bbS)=B\GL_1(\bbS)$.  Since
$\GL_1(\bbS)=\Omega^\infty\mathrm{gl}_1(\bbS)$, we have
$B\GL_1(\bbS)\simeq\Omega^\infty\Sigma\mathrm{gl}_1(\bbS)$, and the
recognition equivalence gives the spectral fiber sequence.

Suppose that the degree map admitted an $E_\infty$-section
$s\colon\Z\to\Pic(\Sp)$.  Let $Y=s(1)$.  Since invertible spectra are
exactly suspensions $S^n$ and $\deg$ induces an isomorphism
$\pi_0\Pic(\Sp)\cong\Z$ \cite[Section 1]{HMS}, we have
$Y\simeq\Sigma\bbS$.
An $E_\infty$-map preserves the coherent braiding.  Here the symmetry
\[
\tau_{Y,Y}\colon Y\wedge Y\longrightarrow Y\wedge Y
\]
is an automorphism of $\Sigma^2\bbS$, hence defines an element of
$\pi_0\Aut(\Sigma^2\bbS)\cong\{\pm1\}$.  Translating from the component
of $Y\wedge Y$ to the identity component of $\Pic(\Sp)$ identifies this
element with the corresponding class in
\[
\pi_1\Pic(\Sp)\cong\pi_0\GL_1(\bbS)
\cong(\pi_0\bbS)^\times\cong\Z/2.
\]
In $\Sp$ the symmetry on
$(\Sigma\bbS)\wedge(\Sigma\bbS)\simeq\Sigma^2\bbS$ is multiplication by
$-1$, which is the nontrivial element of this group.  The discrete group
$\Z$ has only identity morphisms, so its symmetry is strictly trivial
and defines the zero class in $\pi_1\Pic(\Sp)$.  Preservation of the
symmetry under an $E_\infty$-section would therefore force the class of
$\tau_{Y,Y}$ to vanish, a contradiction.
Therefore the sequences
do not split as $E_\infty$-spaces, and hence do not split as spectra by
the recognition equivalence.
\end{proof}

\begin{remark}[Theorem~\ref{thm:Sp} and the main problem]
The fiber sequence of Theorem~\ref{thm:Sp} is the stable-homotopy form of
the main problem (Problem~\ref{prob:main}) for $\cC=\Sp$.  It exhibits the
degree map $\deg\colon\pi_0\Pic(\Sp)\to\Z$ whose values give the possible
degrees in part (a), and the fiber $\Sigma\mathrm{gl}_1(\bbS)$ whose
mapping spaces will describe the twists in part (b).  The non-splitting
statement says that the integer grading of $\Sp$ admits no coherent
$E_\infty$ section: the obstruction to choosing fractional spheres of
prescribed degrees is real and is quantified in
Corollary~\ref{cor:Sp-classification}.
\end{remark}

\begin{corollary}\label{cor:Sp-classification}
Let $X=\Sigma^\infty\operatorname{Sing}G$.  The $\infty$-groupoid of
homotopical $G$-fractional suspensions into $\Sp$ is equivalent to
$\Map_{\Sp}(X,\mathrm{pic}(\Sp))$, and there is a fiber sequence of
mapping spaces
\[
\Map_{\Sp}(X,\Sigma\mathrm{gl}_1(\bbS))
\longrightarrow
\Map_{\Sp}(X,\mathrm{pic}(\Sp))
\longrightarrow
\Map_{\Sp}(X,H\Z).
\]
A degree class $d\in\pi_0\Map_{\Sp}(X,H\Z)$ lifts to a homotopical
$G$-fractional suspension if and only if its image under the connecting
map
\[
\partial\colon
\pi_0\Map_{\Sp}(X,H\Z)\longrightarrow
\pi_0\Map_{\Sp}(X,\Sigma^2\mathrm{gl}_1(\bbS))
\]
vanishes.  Since $X$ is connective, $\Map_{\Sp}(X,H\Z)$ is discrete.  If
$d$ lifts, then the homotopy fiber over a lift is non-canonically
equivalent to $\Map_{\Sp}(X,\Sigma\mathrm{gl}_1(\bbS))$.
\end{corollary}

\begin{proof}
Combine Theorem~\ref{thm:spectral} with Theorem~\ref{thm:Sp}.  The mapping
space $\Map_{\Sp}(X,H\Z)$ is discrete because $X$ is connective and $H\Z$
is $0$-truncated, equivalently $F(X,H\Z)$ is coconnective.  Exactness of
the mapping-space fiber sequence gives the obstruction criterion, and
translation by a chosen lift identifies the fiber over $d$ with the fiber
over $0$.
\end{proof}

\begin{remark}[Corollary~\ref{cor:Sp-classification} and the main problem]
This corollary is the precise answer to parts (a) and (b) of
Problem~\ref{prob:main} for $\cC=\Sp$ at the level of obstruction theory.
A degree class $d\in\pi_0\Map_{\Sp}(X,H\Z)$ arises from a homotopical
$G$-fractional suspension if and only if $\partial(d)=0$, which is part
(a); when this holds, the fiber of
$\Map_{\Sp}(X,\mathrm{pic}(\Sp))\to\Map_{\Sp}(X,H\Z)$ over $d$ is the
twist space of part (b), non-canonically equivalent to
$\Map_{\Sp}(X,\Sigma\mathrm{gl}_1(\bbS))$.  Thus, for $\Sp$, the main
problem is reduced to computing the obstruction map $\partial$ and the
mapping space into $\Sigma\mathrm{gl}_1(\bbS)$.
\end{remark}

\begin{proposition}\label{prop:degree}
Let $G$ be a topological abelian group and $X=\Sigma^\infty\operatorname{Sing}G$.
There is a natural identification
\[
\pi_0\Map_{\Sp}(X,H\Z)
\cong
\Hom_{\Z}\bigl(\pi_0^{\mathrm{path}}(G),\Z\bigr).
\]
A homotopical fractional suspension determines such a homomorphism via its
degree map to $H\Z$, but not every such homomorphism need lift.  If $G$ is
locally path-connected, then path components and connected components
agree, the quotient component group is discrete, and these are exactly the
continuous group homomorphisms $G\to\Z$.
\end{proposition}

\begin{proof}
By recognition,
$\Map_{\Sp}(\Sigma^\infty\operatorname{Sing}G,H\Z)\simeq
\Map_{E_\infty}(\operatorname{Sing}G,\Z)$, where $\Omega^\infty H\Z\simeq\Z$
is discrete.  Since $\Z$ is $0$-truncated, the $\pi_0$ is
$\Hom(\pi_0\operatorname{Sing}G,\Z)$.  If $G$ is locally path-connected,
its components are open and coincide with path components; a continuous
homomorphism to the discrete group $\Z$ factors through the discrete
quotient component group.
\end{proof}

Proposition~\ref{prop:degree} identifies the degree classes occurring in
part (a) of Problem~\ref{prob:main} with homomorphisms
$\pi_0^{\mathrm{path}}(G)\to\Z$.  Hence the lifting question of part (a)
is exactly the question of which of these homomorphisms lift to
$\pi_0\Map_{E_\infty}(\operatorname{Sing}G,\Pic(\Sp))$; for locally
path-connected $G$ this is the question of which continuous
homomorphisms $G\to\Z$ lift.

\begin{corollary}\label{cor:pi0-Sp}
Let $X=\Sigma^\infty\operatorname{Sing}G$.  There is an exact sequence
\[
\begin{gathered}
\lbrack X,\Sigma\mathrm{gl}_1(\bbS)\rbrack
\longrightarrow
\pi_0\Map_{E_\infty}\bigl(\operatorname{Sing}G,\Pic(\Sp)\bigr)
\longrightarrow
\Hom_{\Z}\bigl(\pi_0^{\mathrm{path}}(G),\Z\bigr)
\\
\xrightarrow{\mathrm{obs}}
\lbrack X,\Sigma^2\mathrm{gl}_1(\bbS)\rbrack.
\end{gathered}
\]
Over a liftable degree homomorphism the fiber is a torsor under
$[X,\Sigma\mathrm{gl}_1(\bbS)]$.  When $G$ is locally path-connected, the
degree group may be written
$\Hom_{\mathrm{cont}}(\pi_0^{\mathrm{top}}(G),\Z)$.
\end{corollary}

\begin{proof}
Apply $\pi_0$ to Corollary~\ref{cor:Sp-classification} and use
Proposition~\ref{prop:degree}.
\end{proof}

The exact sequence of Corollary~\ref{cor:pi0-Sp} is the explicit form of
the main problem for $\cC=\Sp$.  Part (a) of Problem~\ref{prob:main} is
answered by the obstruction map $\mathrm{obs}$: a degree homomorphism
lifts if and only if its image in $[X,\Sigma^2\mathrm{gl}_1(\bbS)]$
vanishes.  Part (b) is answered by the torsor statement: once a lift
exists, the set of lifts (the twist classes) is a torsor under
$[X,\Sigma\mathrm{gl}_1(\bbS)]$, while the full twist space is the
corresponding homotopy fiber.  For general $G$ the two displayed mapping
groups are precisely the data that remain to be computed.

\begin{example}\label{ex:Z}
For $G=\Z$ discrete, $\Sigma^\infty\operatorname{Sing}G\simeq H\Z$.  Then
\[
\pi_0\Map_{\Sp}(H\Z,H\Z)\cong\Hom(\Z,\Z)\cong\Z.
\]
The identity degree class does not lift: its obstruction is the connecting
map $H\Z\to\Sigma^2\mathrm{gl}_1(\bbS)$, which is nonzero because there is
no $E_\infty$-section $\Z\to\Pic(\Sp)$
(Theorem~\ref{thm:Sp}).  Thus $n\mapsto S^n$ does not define an
$E_\infty$-fractional suspension of $G=\Z$.  When a class lifts, the twist
component set is a torsor under
$[H\Z,\Sigma\mathrm{gl}_1(\bbS)]$; we do not compute it here.
\end{example}

\begin{example}\label{ex:T}
For the circle group $G=T=K(\Z,1)$ one has
$\Sigma^\infty\operatorname{Sing}T\simeq\Sigma H\Z$.  Since
$\pi_0\Map_{\Sp}(\Sigma H\Z,H\Z)=0$, every homotopical $T$-fractional
suspension has degree zero, and the zero class always lifts.  Its twist
space is
\[
\Map_{\Sp}(\Sigma H\Z,\Sigma\mathrm{gl}_1(\bbS))
\simeq
\Map_{\Sp}(H\Z,\mathrm{gl}_1(\bbS)).
\]
The twist component set is $\pi_0$ of this space.  A homomorphism
$\pi_1(T)=\Z\to\pi_0\GL_1(\bbS)\cong\Z/2$ only prescribes a possible
bottom Postnikov layer; whether it extends to a spectrum map
$H\Z\to\mathrm{gl}_1(\bbS)$ is an obstruction question, discussed
further in \S\ref{sec:prof-postnikov}.
\end{example}

\subsection{Degrees and twists for tori}

The general obstruction and twist description simplifies for tori, because
their associated spectra split into suspensions of Eilenberg--Mac Lane
spectra and mapping spaces out of a direct sum split as products.  This
gives an explicit illustration of the degree and twist answer in
Problem~\ref{prob:main} for this class of groups.

\begin{corollary}\label{cor:torus-degree}
Let $G=T^n\times\Z^r$, where $T^n$ is the $n$-torus and $\Z^r$ is
discrete, and put $X=\Sigma^\infty\operatorname{Sing}G$.  The possible
degree homomorphisms are
\[
\Hom_{\Z}\bigl(\pi_0^{\mathrm{path}}(G),\Z\bigr)=
\begin{cases}
0,&r=0,\\
\Z^r,&r>0.
\end{cases}
\]
A degree homomorphism lifts only when its obstruction in
$[X,\Sigma^2\mathrm{gl}_1(\bbS)]$ vanishes.  Over a liftable class the
twist space is a torsor under
\(\Map_{\Sp}(X,\Sigma\mathrm{gl}_1(\bbS))\); at the level of components
the twist set is a torsor under
\[
\lbrack X,\Sigma\mathrm{gl}_1(\bbS)\rbrack
\cong
[H\Z^{\oplus n},\mathrm{gl}_1(\bbS)]
\times
[H\Z^{\oplus r},\Sigma\mathrm{gl}_1(\bbS)].
\]
For $r=0$ the zero degree class always lifts, and the twist space is
\(\Map_{\Sp}(H\Z^{\oplus n},\mathrm{gl}_1(\bbS))\).
\end{corollary}

\begin{proof}
The associated spectrum is
$\Sigma^\infty\operatorname{Sing}(T^n\times\Z^r)
\simeq\Sigma H\Z^{\oplus n}\oplus H\Z^{\oplus r}$.
Mapping spaces out of a direct sum split as products, and
$\Map_{\Sp}(\Sigma H\Z^{\oplus n},\Sigma\mathrm{gl}_1(\bbS))\simeq
\Map_{\Sp}(H\Z^{\oplus n},\mathrm{gl}_1(\bbS))$.  The degree statement follows
from Proposition~\ref{prop:degree}.
\end{proof}

In terms of Problem~\ref{prob:main}, Corollary~\ref{cor:torus-degree}
gives the complete formal answer for $G=T^n\times\Z^r$: the possible
degrees in part (a) form $0$ when $r=0$ and $\Z^r$ when $r>0$, lifting is
governed by the stated obstruction class in
$[X,\Sigma^2\mathrm{gl}_1(\bbS)]$, and the twist classes in part (b)
form a torsor under the displayed product of mapping groups.  In
particular, when $r=0$ the zero degree always lifts, so the classification
reduces entirely to the twist space
$\Map_{\Sp}(H\Z^{\oplus n},\mathrm{gl}_1(\bbS))$.

\section{Strict profinite Picard categories and the \texorpdfstring{$K(1)$}{K(1)}-local degree}\label{sec:profinite}

Here we pass from the homotopical notion of fractional suspension to the
strict profinite variant.  The goal is twofold: first, to classify strict
continuous degrees for a category whose Picard space is homotopically
discrete; second, to record the Hopkins--Mahowald--Sadofsky and Strickland
computation of the $K(1)$-local Picard group, which supplies the profinite
target in the main examples.  This section addresses part (c) of
Problem~\ref{prob:main}.  We emphasize that the strict classification
ignores higher homotopy groups of the Picard space, so it does not solve the
homotopical twist problem for $\Sp_{K(1)}$; the final subsection explains
what a Postnikov computation of those twists would involve.

Whenever an abelian group $P$ is said to be profinite, it is equipped with
its profinite topology.  The strict notion below records only a continuous
homomorphism into the component group; it is not a classification of
objects in $\Pic(\cC)$ when $\Pic(\cC)$ has higher homotopy groups.

\begin{definition}\label{def:strict-frac}
Let $\cC$ be a stable symmetric monoidal category and suppose that
$P=\pi_0\Pic(\cC)$ is endowed with a topology.  A \emph{strict
$G$-fractional suspension} on $\cC$ is a continuous group homomorphism
$G\to P$.  When $P$ is profinite, the homomorphism is also called a
\emph{strict continuous degree}.
\end{definition}

\begin{proposition}\label{prop:profinite-Pic}
Let $\cC$ be a stable symmetric monoidal category such that
$\pi_n\Pic(\cC)=0$ for $n>0$, and suppose that
$P:=\pi_0\Pic(\cC)$ is endowed with a profinite topology.  Then for every
Hausdorff topological abelian group $G$ the set of strict continuous
$G$-fractional suspensions on $\cC$ is naturally in bijection with
\[
\Hom_{\mathrm{cont}}\bigl(\widehat G,P\bigr).
\]
In particular, if $G$ is connected, only the trivial strict suspension
exists.
\end{proposition}

\begin{proof}
By Definition~\ref{def:strict-frac} this is the set of continuous
homomorphisms $G\to P$.  Lemma~\ref{lem:profinite-factor} gives the
bijection.  If $G$ is connected, its image in a totally disconnected
profinite group is connected, hence trivial.
\end{proof}

\begin{remark}\label{rem:profinite-limit}
The proposition applies to a homotopically discrete Picard space with a
chosen profinite topology on its component group.  It does not classify
homotopical fractional suspensions into $\Sp_{K(1)}$, whose Picard space
has nonzero higher homotopy groups.
\end{remark}

\begin{theorem}[Hopkins--Mahowald--Sadofsky; Strickland]\label{thm:picard-1}
Let $p$ be an odd prime.  As a profinite group for the inverse-limit
topology,
\[
\pi_0\Pic(\Sp_{K(1)})\cong
\Z_p\times\Z/(2p-2)
\cong
\varprojlim_k\Z/(p^k(2p-2)).
\]
At $p=2$, with the product topology on the right (where $\Z/2$ and
$\Z/4$ are discrete and $\Z_2$ has its $2$-adic topology), one has
\[
\pi_0\Pic(\Sp_{K(1)})\cong\Z/2\times\Z_2\times\Z/4,
\]
which is not procyclic.
\end{theorem}

\begin{proof}
This is the height-one computation of Hopkins--Mahowald--Sadofsky
\cite{HMS}, as presented by Strickland \cite{Strickland}; the
inverse-limit topology and the local degree map are described in
\cite[Proposition~14.3]{HoveyStrickland}.  For odd $p$ the displayed
procyclic description follows from the Chinese remainder theorem.  The
$p=2$ decomposition is the height-one entry of the same computation; the
table in \cite[\S2.4]{BSSW} lists both the algebraic group
$\Z_2\oplus(\Z/2)^{\oplus2}$ and the topological group, which has an
exotic extension giving the $\Z/4$ factor displayed above.
\end{proof}

\begin{theorem}\label{thm:K1-degree}
Let $p>2$, put $M=2p-2$, and let $G$ be a Hausdorff topological abelian
group.  Then
\[
\operatorname{Hom}_{\mathrm{cont}}\bigl(G,\pi_0\Pic(\Sp_{K(1)})\bigr)
\cong
\operatorname{Hom}_{\mathrm{cont}}\bigl(\widehat G,\Z_p\bigr)
\times
\operatorname{Hom}_{\mathrm{cont}}\bigl(\widehat G,\Z/M\bigr).
\]
Consequently a nontrivial strict continuous degree exists if and only if
at least one of the following holds:
\begin{enumerate}
\item $\widehat G$ has a quotient isomorphic to $\Z_p$;
\item $\widehat G$ has a nontrivial finite cyclic quotient whose order
divides $M$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:picard-1} and Lemma~\ref{lem:profinite-factor} it
suffices to classify continuous homomorphisms from $\widehat G$ to
$\Z_p\times\Z/M$.  A nonzero continuous map $\widehat G\to\Z_p$ has
compact closed image, which is a nonzero closed subgroup of $\Z_p$, hence
of the form $p^a\Z_p\cong\Z_p$ (the first-factor case of
Lemma~\ref{lem:closed-subgroup}); its quotient by the kernel is therefore
isomorphic to $\Z_p$.  A nonzero continuous map
$\widehat G\to\Z/M$ has nontrivial finite cyclic image of order dividing
$M$, giving the second condition.  A homomorphism into the product is
trivial exactly when both components are trivial.
\end{proof}

\begin{corollary}\label{cor:compact-K1}
Let $p>2$ and let $G$ be a compact Hausdorff abelian group.  Every
continuous homomorphism $G\to\pi_0\Pic(\Sp_{K(1)})$ factors through the
totally disconnected quotient $G/G^\circ$; a nontrivial one exists exactly
under the two quotient conditions of Theorem~\ref{thm:K1-degree} for
$G/G^\circ$.
\end{corollary}

\begin{proof}
For compact $G$ the profinite completion is $G/G^\circ$.  Apply
Lemma~\ref{lem:profinite-factor} and Theorem~\ref{thm:K1-degree}.
\end{proof}

\begin{example}\label{ex:K1-Z}
For $G=\Z$ discrete, $\widehat G=\widehat\Z$ projects onto $\Z_p$ and has
finite quotients $\Z/p^n$.  Composing the inclusion
$\Z\hookrightarrow\widehat\Z$ with a projection gives nontrivial
continuous homomorphisms $\Z\to\pi_0\Pic(\Sp_{K(1)})$, for instance
$n\mapsto(n,0)\in\Z_p\times\Z/(2p-2)$.  The image of $\Z$ in $\Z_p$ is
dense but not closed, which shows why a formulation using only closed
subgroups of the target (or of the profinite completion) is insufficient.
\end{example}

\begin{example}\label{ex:K1-Zp}
For $G=\Z_p$ with its profinite topology, $\widehat G=\Z_p$; the map
$x\mapsto(x,0)$ is a nontrivial continuous homomorphism into
$\pi_0\Pic(\Sp_{K(1)})$.
\end{example}

\begin{example}\label{ex:K1-T}
For $G=T=S^1_{\mathrm{top}}$, the profinite completion is trivial, so
there is no nontrivial strict continuous degree.  In the homotopical
Picard-space picture the twist space over the identity component is
\[
\Map_{\Sp_{K(1)}}\bigl(L_{K(1)}\Sigma H\Z,\,
L_{K(1)}\Sigma\mathrm{gl}_1(S^0_{K(1)})\bigr),
\]
equivalently
\[
\Map_{\Sp}\bigl(H\Z,L_{K(1)}\mathrm{gl}_1(S^0_{K(1)})\bigr).
\]
This is not classified by Theorem~\ref{thm:K1-degree}.
\end{example}

\subsection{Postnikov remarks on maps into \texorpdfstring{$\mathrm{gl}_1$}{gl\_1}}\label{sec:prof-postnikov}

The strict degree criterion of Theorem~\ref{thm:K1-degree} concerns only
the component group.  This subsection records what is known and what is not
known about the higher Postnikov layers of maps into the units of a ring
spectrum, using the circle group $T$ as the basic example.  Its purpose is
to delimit the scope of the strict results: the coefficient groups are
accessible, but the actual obstruction and twist spaces of
Problem~\ref{prob:main} require a separate computation.

For an $E_\infty$ ring spectrum $R$ one has
\[
\pi_0(\mathrm{gl}_1R)\cong(\pi_0R)^\times,
\qquad
\pi_q(\mathrm{gl}_1R)\cong\pi_qR\quad(q\ge1)
\]
\cite[\S5.2.2]{Lurie}.  For $R=\bbS$, a map
$H\Z\to\mathrm{gl}_1(\bbS)$ with a prescribed nonzero mod-$2$ class in
$\pi_0$ would have to lift the mod-$2$ reduction
$\rho\colon H\Z\to H(\Z/2)$ through the Postnikov tower of
$\mathrm{gl}_1(\bbS)$.  The first possible obstruction group is
\[
[H\Z,\Sigma^2H(\Z/2)]\cong H^2(H\Z;\Z/2),
\]
which is nonzero: the reduction class followed by the stable Steenrod
operation
\[
\mathrm{Sq}^2\colon H(\Z/2)\to\Sigma^2H(\Z/2)
\]
(cf.\ the space-level treatment in \cite{MosherTangora}) gives a
nonzero class in degree two.  This only shows that the coefficient
group of the first potential obstruction is nonzero.  The actual
obstruction is the composite $\rho$ followed by the Postnikov
$k$-invariant
\[
k_1\in [H(\Z/2),\Sigma^2H(\Z/2)].
\]
The nonvanishing of the coefficient group does not by itself imply that
this composite is nonzero.  For the $2$-complete sphere the first
$k$-invariant of $\mathrm{gl}_1(\bbS^\wedge_2)$ is known to be
$\mathrm{Sq}^2\circ H(\mathrm{sgn})$; see the calculation recalled in the
proof of \cite[Lemma~5.6]{Ji}.  For the integral sphere, the
corresponding integral first $k$-invariant is not computed here and
must be checked separately; it is not needed for any of the main
results of this paper.

For $R=S^0_{K(1)}$ at $p>2$, one has
$\pi_0(S^0_{K(1)})\cong\Z_p$
(Corollary~\ref{cor:K1-sphere}) and hence
\[
\pi_0\bigl(\mathrm{gl}_1(S^0_{K(1)})\bigr)\cong\Z_p^\times.
\]
The positive even homotopy groups vanish, while for odd
$q=2j-1>0$ with $j\ge1$ one has
$\pi_q(S^0_{K(1)})\cong\Z/p^{v_p(m^j-1)}$ when $p-1\mid j$, and
$\pi_q(S^0_{K(1)})=0$ otherwise.  A Postnikov
calculation of
\[
\Map_{\Sp}\bigl(H\Z,\mathrm{gl}_1(S^0_{K(1)})\bigr)
\]
would therefore involve the corresponding finite $p$-primary
coefficients.  We do not carry out that calculation here; see
Problem~\ref{prob:twists-K1}.

\section{The Picard spectrum and stable stems}\label{sec:stable-stems}

This brief section records the homotopy groups of the Picard spectrum of
$\Sp$ and the first stable stems.  These groups are the coefficients that
enter the obstruction and twist spaces of
Corollary~\ref{cor:Sp-classification}; in particular, they describe the
first Postnikov layers of maps from Eilenberg--Mac Lane spectra into
$\Sigma\mathrm{gl}_1(\bbS)$.  The section provides the computational input
for part (b) of Problem~\ref{prob:main}, while making clear that knowing
the coefficient groups does not by itself determine the full mapping
spaces.

\begin{theorem}\label{thm:pic-homotopy}
For the stable homotopy category,
\[
\pi_n(\mathrm{pic}(\Sp))\cong
\begin{cases}
\Z,&n=0,\\
\Z/2,&n=1,\\
\pi_{n-1}(\bbS),&n\ge2.
\end{cases}
\]
\end{theorem}

\begin{proof}
Use the fiber sequence
$\Sigma\mathrm{gl}_1(\bbS)\to\mathrm{pic}(\Sp)\to H\Z$ from
Theorem~\ref{thm:Sp}.  Since $H\Z$ has homotopy only in degree $0$, and
\[
\pi_0(\mathrm{gl}_1(\bbS))\cong(\pi_0\bbS)^\times\cong\Z/2,
\qquad
\pi_n(\mathrm{gl}_1(\bbS))\cong\pi_n(\bbS)\quad(n\ge1)
\]
\cite[\S5.2.2]{Lurie}, the long exact sequence gives the result.
\end{proof}

\begin{corollary}\label{cor:first-stems}
The first stable stems are
\[
\begin{array}{c|cccccccc}
n&0&1&2&3&4&5&6&7\\ \hline
\pi_n(\bbS)&\Z&\Z/2&\Z/2&\Z/24&0&0&\Z/2&\Z/240.
\end{array}
\]
\end{corollary}

\begin{proof}
These are the classical low-dimensional stable stems
\cite{Ravenel}.
\end{proof}

\begin{proposition}\label{prop:detection}
Let $n\ge1$ and let $G=K(\Z,n)$.  The twist part of a homotopical
$G$-fractional suspension into $\Sp$ is
\[
\Map_{\Sp}\bigl(\Sigma^nH\Z,\Sigma\mathrm{gl}_1(\bbS)\bigr).
\]
The first Postnikov coefficient group contributing to the bottom layer
of a map $\Sigma^nH\Z\to\Sigma\mathrm{gl}_1(\bbS)$ is
$\pi_n(\Sigma\mathrm{gl}_1(\bbS))$, which is $\Z/2$ for $n=1$ and
$\pi_{n-1}(\bbS)$ for $n\ge2$.  For $n=1,2,3$ these groups are generated
respectively by the sign class, the Hopf map $\eta$, and its square
$\eta^2$; for $n=4$ one has
$\pi_4(\Sigma\mathrm{gl}_1(\bbS))\cong\pi_3(\bbS)\cong\Z/24$, which
equals the image-of-$J$ subgroup in this degree.
These identifications give necessary first Postnikov layers; they do not
assert that every element of these coefficient groups is realized by a
map from $\Sigma^nH\Z$.
\end{proposition}

\begin{proof}
The group $\pi_n(\Sigma\mathrm{gl}_1(\bbS))$ equals $\Z/2$ for
$n=1$ and $\pi_{n-1}(\bbS)$ for $n\ge2$, by
Theorem~\ref{thm:pic-homotopy} and the stable stems recalled in
Corollary~\ref{cor:first-stems}.  The groups for $n=1,2,3,4$ are
therefore as displayed; no assertion about realization of higher
Postnikov layers is made here.
\end{proof}

\section{Adams fibers and the height-one Picard identification}\label{sec:adams}

This section gives the technical core of the height-one discussion.  At
chromatic height zero the relevant localization is rational spectra
$\Sp_{K(0)}\simeq\Sp_{H\Q}$, whose Picard group is simply $\Z$ (and
the integral stable category $\Sp$ also has Picard group $\Z$).
Height one is the first chromatic height at which the Picard
group acquires a pro-$p$ continuous part, and it is computable because
Morava $K(1)$-local spectra can be modeled by $p$-complete $K$-theory
with its Adams operations.  We first record the Adams-fiber
computation, then state the height-one Picard identification with its
normalization, and finally separate the three notions that are often
conflated: the full even Picard subgroup, the kernel of local degree,
and ordinary even suspensions.  In terms of the main problem, this section
describes the invertible objects that supply the possible fractional
degrees in the $K(1)$-local setting and computes the homotopy groups of
the corresponding fractional spheres; it does not compute the general
mapping spaces of Problem~\ref{prob:main}.

\subsection{Adams fibers}

In this subsection we fix the \(p\)-complete $K$-theory model, define the
Adams fibers $F(u)$, and compute their homotopy groups by the long exact
sequence.  This is the elementary input behind the fractional spheres used
in the rest of the section.

Let $p>2$.  Since
\[
\Z_p^\times\cong\mu_{p-1}\times(1+p\Z_p)\cong\Z/(p-1)\times\Z_p,
\]
the group $\Z_p^\times$ is procyclic.  Choose a topological generator
$m$ of $\Z_p^\times$.  Let $K=K_p$ denote $p$-complete complex
$K$-theory, with $\pi_{2j}(K)\cong\Z_p$ for every $j\in\Z$ and
$\pi_{2j+1}(K)=0$.  The Adams operation $\psi=\psi^m\colon K\to K$
acts on $\pi_{2j}(K)$ by multiplication by $m^j$.  For $u\in\Z_p$, let
also $u\colon K\to K$ denote scalar multiplication, and define
\[
F(u):=\operatorname{fib}\bigl(\psi-u\colon K\to K\bigr).
\]

\begin{theorem}\label{thm:fractional-stems}
The homotopy groups of $F(u)$ are
\[
\pi_{2j}(F(u))\cong\ker(m^j-u\colon\Z_p\to\Z_p),
\]
\[
\pi_{2j-1}(F(u))\cong\operatorname{coker}(m^j-u\colon\Z_p\to\Z_p).
\]
In particular:
\begin{enumerate}
\item If $u\notin\{m^j:j\in\Z\}$, then
\[
\pi_{2j}(F(u))=0,\qquad
\pi_{2j-1}(F(u))\cong\Z_p/(m^j-u),
\]
a finite $p$-group (possibly trivial when $m^j-u$ is a unit).
\item If $u=m^k$ with $k\in\Z$, then
\[
\pi_{2k}(F(u))\cong\Z_p,\qquad
\pi_{2k-1}(F(u))\cong\Z_p,
\]
while for $j\ne k$,
\[
\pi_{2j}(F(u))=0,\qquad
\pi_{2j-1}(F(u))\cong\Z_p/(m^j-m^k).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
The long exact sequence of the fiber sequence
$F(u)\to K\xrightarrow{\psi-u}K$ gives
\[
0\to\pi_{2j}(F(u))\to\Z_p
\xrightarrow{m^j-u}\Z_p
\to\pi_{2j-1}(F(u))\to0.
\]
Thus $\pi_{2j}(F(u))$ is the kernel and $\pi_{2j-1}(F(u))$ is the
cokernel of multiplication by $m^j-u$.
\end{proof}

\begin{corollary}[The $K(1)$-local sphere]\label{cor:K1-sphere}
For $u=1$ one has $F(1)\simeq S^0_{K(1)}$.  Hence
\[
\pi_{2j-1}(S^0_{K(1)})\cong\Z_p/(m^j-1)\quad(j\ne0),
\]
and $\pi_0(S^0_{K(1)})\cong\pi_{-1}(S^0_{K(1)})\cong\Z_p$.  For $j\ge1$
the order of the group in degree $2j-1$ is $p^{v_p(m^j-1)}$; it is
trivial when $p-1\nmid j$.  This agrees with the $p$-primary image of $J$
in degree $2j-1$ \cite{Adams}.
\end{corollary}

\begin{proof}
Write $K\simeq\bigvee_{i=0}^{p-2}\Sigma^{2i}L$, with $L$ the
$p$-complete Adams summand.  For the map $\psi-1$, only the $i=0$
summand contributes: on $\pi_{2i+2r(p-1)}(K)$ the eigenvalue modulo $p$
of $\psi^m$ is $m^i$, which is not $1$ for $i\ne0$, so the map is an
isomorphism on homotopy and its fiber vanishes.  The fiber on $L$
is the standard Adams-summand model for the $K(1)$-local sphere
\cite{HMS}; the homotopy computation is Theorem~\ref{thm:fractional-stems}
at $u=1$.

For a topological generator $m$ of $\Z_p^\times$ one has
$m^{p-1}\in 1+p\Z_p$ and $m^{p-1}\notin1+p^2\Z_p$: indeed,
$\Z_p^\times\cong\mu_{p-1}\times(1+p\Z_p)$ and $1+p\Z_p\cong\Z_p$ via
the $p$-adic logarithm, so a topological generator has nontrivial
first component and generates the second factor; raising to $p-1$
kills the first component and acts by an automorphism on the second.
Hence $v_p(m^{p-1}-1)=1$.  When $p-1\mid j$ and $j\neq0$, writing
$j=(p-1)k$ and applying the $p$-adic valuation to
\[
m^j-1=(1+p a)^k-1,\qquad a\in\Z_p^\times,
\]
gives the usual lifting-the-exponent formula
$v_p(m^j-1)=v_p(pa)+v_p(k)=1+v_p\bigl(j/(p-1)\bigr)$.
By the $p$-adic denominator formula for Bernoulli numbers (a
consequence of von Staudt--Clausen and the Kummer congruences), this
agrees with the $p$-adic valuation of the denominator of
$B_{2\ell}/4\ell$ when $j=2\ell$; the identification with the image of
$J$ is Adams's theorem \cite{Adams}.
\end{proof}

\begin{remark}\label{rem:K1-integer-stems}
For $p>2$ and $k\ge1$, the $p$-primary image of $J$ in degree $4k-1$
coincides with $\pi_{4k-1}(S^0_{K(1)})$:
\[
\pi_{4k-1}(S^0_{K(1)})\cong\Z/p^{d_{p,k}},
\]
where $d_{p,k}$ is the $p$-adic valuation of the denominator of
$B_{2k}/4k$ (with $\Z/p^0=0$) \cite{Adams}.  The Adams-fiber formula at
$u=1$ recovers this family; it does not produce new ordinary stable stems
outside the image of $J$.
\end{remark}

\subsection{The precise height-one Picard identification}

This subsection states the height-one comparison between units in
$\Z_p$ and even invertible $K(1)$-local spectra, together with all
normalization choices needed to make the identification unambiguous.  It
also separates the full even Picard subgroup, the kernel of the local
degree map, and the ordinary even suspensions.  The result identifies the
invertible objects relevant to Problem~\ref{prob:main} at height one; the
remaining homotopical mapping-space questions are left to
Section~\ref{sec:open}.

We now fix the normalization needed in the rest of the paper.  Let
\[
\deg_{K(1)}\colon \pi_0\Pic(\Sp_{K(1)})\longrightarrow \Z/(2p-2)
\]
be the $K(1)$-local degree map, and define
\[
\Pic_{\mathrm{ev}}
:=\ker\bigl(\pi_0\Pic(\Sp_{K(1)})\to\Z/2\bigr),
\qquad
\Pic_{\deg0}
:=\ker\deg_{K(1)}.
\]
The second map is induced by reduction of the local degree modulo $2$.
Thus $\Pic_{\mathrm{ev}}$ is the index-two subgroup of even-degree
objects, and $\Pic_{\deg0}$ is an index-$(2p-2)$ subgroup isomorphic to
$\Z_p$.  Here the continuity of $\deg_{K(1)}$ for the inverse-limit
topology, and the normalization \(\deg_{K(1)}[\Sigma^nS^0_{K(1)}]
\equiv n\pmod{2p-2}\), are part of the height-one computation
\cite[Proposition~14.3]{HoveyStrickland}.

There are two coordinate conventions to make explicit.  First, consider
the short exact sequence
\[
0\longrightarrow\Pic_{\deg0}\longrightarrow
\pi_0\Pic(\Sp_{K(1)})\xrightarrow{\ \deg_{K(1)}\ }\Z/(2p-2)
\longrightarrow0.
\]
A direct-sum decomposition of the middle term is equivalent to a
continuous group section of $\deg_{K(1)}$.  Choose a continuous
isomorphism
\[
\phi\colon \Z_p\times\Z/(2p-2)\xrightarrow{\ \sim\ }
\pi_0\Pic(\Sp_{K(1)})
\]
from Theorem~\ref{thm:picard-1}.  Since the target of $\deg_{K(1)}$ has
order prime to $p$, every continuous homomorphism from the pro-$p$
factor $\Z_p$ to $\Z/(2p-2)$ is trivial.  Hence $\deg_{K(1)}\circ\phi$
kills $\Z_p\times0$ and induces a map
$\Z/(2p-2)\to\Z/(2p-2)$, which is surjective because $\deg_{K(1)}$ is
surjective (for instance, $\deg_{K(1)}[\Sigma S^0_{K(1)}]$ generates
the target).  A surjective endomorphism of the finite cyclic group
$\Z/(2p-2)$ is an automorphism.  Consequently
\[
\ker\deg_{K(1)}
=\phi(\Z_p\times0)\cong\Z_p,
\]
and the inverse of the induced automorphism on the finite factor gives a
continuous section $\sigma$ of $\deg_{K(1)}$.  Moreover, this section is
unique: the difference of two sections is a homomorphism
\[
\Z/(2p-2)\longrightarrow\Pic_{\deg0}\cong\Z_p,
\]
which must be zero because $\Z_p$ is torsion-free.  We denote this unique
section by $\sigma$.  It gives a decomposition \(z=x+\sigma(r)\) of every
Picard class $z\in\pi_0\Pic(\Sp_{K(1)})$, with
$x\in\Pic_{\deg0}$ and $r=\deg_{K(1)}(z)\in\Z/(2p-2)$.  Second, to
write the first coordinate as an element of $\Z_p$, we use the
$p$-adic logarithm and exponential.  For $p>2$,
\[
\log\colon 1+p\Z_p\xrightarrow{\ \sim\ }p\Z_p,\qquad
\lambda(u):=\frac{\log u}{p}\in\Z_p,
\]
is an isomorphism of topological groups, with inverse
\[
\alpha\longmapsto u(\alpha):=\exp(p\alpha)\in1+p\Z_p.
\]
Theorem~\ref{thm:adams-pic} identifies $1+p\Z_p$ with
$\Pic_{\deg0}$ via $u\mapsto[F(u)]$.  Hence the additive coordinate
$\alpha$ of a class $x\in\Pic_{\deg0}$ is characterized by
\[
x=[F(u(\alpha))],\qquad u(\alpha)=\exp(p\alpha),
\]
and does not require any additional choice beyond the fixed Adams
generator $m$.  Using the unique section $\sigma$, every class of
$\Pic_{\mathrm{ev}}$ is uniquely written as
$x+\sigma(2r)$, with $x=[F(u(\alpha))]$ for $\alpha\in\Z_p$ and
$2r\in2\Z/(2p-2)$; we abbreviate this decomposition by
$(\alpha,2r)$.  Once $m$ and the normalization of the logarithm are
fixed, both coordinates are intrinsic.

\begin{theorem}[Adams fibers and the even Picard subgroup]\label{thm:adams-pic}
Let $p>2$, and fix the topological generator $m$ of $\Z_p^\times$ chosen
above.  The assignment $u\mapsto[F(u)]$ restricts to a group
isomorphism
\[
\Z_p^\times\xrightarrow{\ \sim\ }\Pic_{\mathrm{ev}}.
\]
It is an isomorphism of profinite groups for the $p$-adic topology on
$\Z_p^\times$ and the inverse-limit topology on
$\Pic_{\mathrm{ev}}\subseteq\pi_0\Pic(\Sp_{K(1)})$.  Moreover:
\begin{enumerate}
\item[(i)] every $F(u)$ with $u\in\Z_p^\times$ is an invertible object of
$\Sp_{K(1)}$;
\item[(ii)] the subgroup $\Pic_{\deg0}\subseteq\Pic_{\mathrm{ev}}$ corresponds
under this isomorphism to
\[
1+p\Z_p\subseteq\Z_p^\times;
\]
\item[(iii)] for $u\in p\Z_p$, the fiber $F(u)$ is contractible and hence not
invertible.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $K\simeq\bigvee_{i=0}^{p-2}\Sigma^{2i}L$, where $L$ is the
$p$-complete Adams summand with
$\pi_{2r(p-1)}(L)\cong\Z_p$.  On the $i$-th summand, $\psi^m$ acts on
$\pi_{2i+2r(p-1)}(K)$ by multiplication by $m^{i+r(p-1)}$.  Let
$u\in\Z_p^\times$, and choose the unique $i_0\in\{0,\dots,p-2\}$ with
$m^{i_0}\equiv u\pmod p$.  For $i\ne i_0$ one has
$u m^{-i}\not\equiv1\pmod p$, so $\psi^m-u$ acts on the homotopy groups
of the $i$-th summand by a $p$-adic unit; hence that summand is acyclic
for $\psi^m-u$ and contributes nothing to the fiber.  On the surviving
summand $i=i_0$, after shifting by $2i_0$ and absorbing the unit
$m^{i_0}$, the map is of the form $\psi_L-v$ with
$v=u m^{-i_0}\in1+p\Z_p$.  If
\[
F_L(v):=\operatorname{fib}(\psi_L-v\colon L\to L)
\]
denotes the corresponding Adams fiber on the Adams summand $L$, then
\[
F(u)\simeq \Sigma^{2i_0}F_L(v),
\]
so the local degree of $[F(u)]$ is $2i_0\bmod 2p-2$.

We use the following standard height-one Adams-summand theorem of
Hopkins--Mahowald--Sadofsky \cite[Section~2]{HMS}, in the formulation
given by Strickland \cite{Strickland} and summarized in
\cite[\S2.4]{BSSW}.  Assertions (a)--(c) below are the exact external
input used in the remainder of this proof; they are the part of the
height-one calculation that does not follow from the elementary
long-exact-sequence computation of
Theorem~\ref{thm:fractional-stems}.  All subsequent steps are formal
deductions from (a)--(c) and the homotopy calculation already made.
The generator $m$ is fixed throughout; changing $m$ changes the
representatives $F(u)$ and hence the parametrization below.  For $p>2$:
\begin{enumerate}
\item[(a)] for every $u\in\Z_p^\times$, the fiber $F(u)$ is an invertible
$K(1)$-local spectrum of rank one over $K(1)_*$;
\item[(b)] the assignment $u\mapsto[F(u)]$ is a group homomorphism, i.e.
\[
[F(u)\wedge_{K(1)}F(v)]=[F(uv)],
\]
where $\wedge_{K(1)}$ denotes the $K(1)$-local smash product, and
$F(1)\simeq S^0_{K(1)}$ as in Corollary~\ref{cor:K1-sphere};
\item[(c)] its restriction to the pro-$p$ subgroup $1+p\Z_p$ gives an
isomorphism of profinite groups
\[
1+p\Z_p\xrightarrow{\ \sim\ }\Pic_{\deg0}.
\]
\end{enumerate}
Assertion (c) is the pro-$p$ part of the height-one comparison
isomorphism
$\varepsilon\colon\pi_0\Pic(\Sp_{K(1)})\xrightarrow{\sim}
\Pic_{1,p}^{\mathrm{alg}}$.  The quotient
$\Pic_{\mathrm{ev}}/\Pic_{\deg0}\cong\Z/(p-1)$ is accounted for by the
prime-to-$p$ quotient $\Z_p^\times/(1+p\Z_p)$; the remaining factor
$\Z/2$ in the full cyclic factor $\Z/(2p-2)$ is represented by an
odd-degree invertible object, such as $\Sigma\bbS_{K(1)}$.

We now deduce the full identification.  By (a), for every
$u\in\Z_p^\times$ the class $[F(u)]$ is invertible, and by the degree
calculation above it is even:
\[
\deg_{K(1)}[F(u)]=2i_0\equiv0\pmod 2.
\]
Thus $[F(u)]\in\Pic_{\mathrm{ev}}$.  Let $X\in\Pic_{\mathrm{ev}}$ be
arbitrary.  Its local degree is even, hence has the form
$2i_0\bmod 2p-2$ for a unique $i_0\in\{0,\dots,p-2\}$.  Then
\[
Y:=X\wedge_{K(1)}F(m^{i_0})^{-1}
\]
has local degree zero, so $Y\in\Pic_{\deg0}$.  By (c) there is a unique
$v\in1+p\Z_p$ with $Y=[F(v)]$.  Therefore
\[
X=[F(m^{i_0}v)]
\]
by the group law (b), which proves surjectivity onto $\Pic_{\mathrm{ev}}$;
here we use that the inverse of $[F(m^{i_0})]$ is supplied by
$[F(m^{-i_0})]$ via (b) and $F(1)\simeq S^0_{K(1)}$.

For injectivity, suppose $[F(u)]=[F(w)]$.  Their local degrees agree, so
the corresponding integers $i_0(u)$ and $i_0(w)$ are equal.  Write
\[
u=m^{i_0}u',\qquad w=m^{i_0}w',
\qquad u',w'\in1+p\Z_p.
\]
Using (b) and cancelling the invertible class $[F(m^{i_0})]$ gives
$[F(u')]=[F(w')]$.  Since $u',w'\in1+p\Z_p$, assertion (c) implies
$u'=w'$, hence $u=w$.  Thus $u\mapsto[F(u)]$ is a bijection
$\Z_p^\times\to\Pic_{\mathrm{ev}}$.

For continuity, note that $1+p\Z_p\subseteq\Z_p^\times$ and
$\Pic_{\deg0}\subseteq\Pic_{\mathrm{ev}}$ are open subgroups of finite
index (they are closed and of finite index in profinite groups).
Assertion (c) identifies the restriction of $u\mapsto[F(u)]$ on
$1+p\Z_p$ with a homeomorphism onto $\Pic_{\deg0}$.  The induced map
on the finite quotients
$\Z_p^\times/(1+p\Z_p)\cong\Z/(p-1)\cong
\Pic_{\mathrm{ev}}/\Pic_{\deg0}$ is a continuous map of finite discrete
groups.  Since the source and target are finite unions of translates of
these open subgroups, the resulting map is continuous.  Since
$\Z_p^\times$ is compact and the profinite group $\Pic_{\mathrm{ev}}$
is Hausdorff, this continuous bijection is also a homeomorphism.  This
proves that the map is an isomorphism of profinite groups.

Finally, the degree of $F(u)$ is zero exactly when $i_0=0$, i.e.\ when
$u\equiv1\pmod p$, which is precisely $u\in1+p\Z_p$; this gives (ii).
For $u\in p\Z_p$, every $m^j-u$ is a $p$-adic unit, so
Theorem~\ref{thm:fractional-stems} shows that all homotopy groups of
$F(u)$ vanish; hence $F(u)\simeq0$ and it is not invertible.  This
proves (iii).
\end{proof}

\begin{corollary}\label{cor:adams-special}
For $k\in\Z$,
\[
F(m^k)\simeq\Sigma^{2k}S^0_{K(1)}.
\]
For $u\notin\{m^k:k\in\Z\}$, the fiber $F(u)$ has trivial even homotopy
groups and finite (possibly trivial) odd homotopy groups; it is
contractible exactly when $u\in p\Z_p$.  For
$u\in\Z_p^\times\setminus\{m^k\}$, $F(u)$ is invertible by
Theorem~\ref{thm:adams-pic}, but it is not a literal even sphere
suspension.
\end{corollary}

\begin{proof}
For $u=m^k$, use a Bott class $\beta\in\pi_2(K)$ and Bott periodicity:
multiplication by $\beta^k$ conjugates $\psi-m^k$ to a unit multiple of
$\psi-1$ after shifting by $2k$, so
$F(m^k)\simeq\Sigma^{2k}F(1)\simeq\Sigma^{2k}S^0_{K(1)}$ using
Corollary~\ref{cor:K1-sphere}.  The assertions for $u\notin\{m^k\}$ and
$u\in p\Z_p$ follow from Theorem~\ref{thm:fractional-stems} and
Theorem~\ref{thm:adams-pic}; vanishing of all homotopy groups in the
case $u\in p\Z_p$ implies contractibility in the stable homotopy
category.
\end{proof}

\begin{remark}\label{rem:even-vs-suspensions}
The preceding results separate three subgroups/collections:
\begin{itemize}
\item all invertible Adams fibers $F(u)$ with $u\in\Z_p^\times$ form the
full even Picard subgroup $\Pic_{\mathrm{ev}}\cong\Z_p^\times$;
\item the kernel of local degree $\Pic_{\deg0}\cong\Z_p$ corresponds to
the pro-$p$ subgroup $1+p\Z_p$;
\item the ordinary even suspensions $\Sigma^{2k}S^0_{K(1)}$ correspond to
the countable cyclic subgroup $\{m^k:k\in\Z\}\subseteq\Z_p^\times$.
\end{itemize}
Thus $F(m^k)\simeq\Sigma^{2k}S^0_{K(1)}$ has degree zero, and hence
lies in $\Pic_{\deg0}$ (with second coordinate $0$ in the decomposition
determined by the local-degree map), exactly when $p-1\mid k$.
\end{remark}

\begin{definition}[Picard-graded sphere]\label{def:frac-sphere}
For $\alpha\in\Z_p$, put
\[
u(\alpha):=\exp(p\alpha)\in1+p\Z_p.
\]
Equivalently, $\alpha=\log(u(\alpha))/p$, and
$[F(u(\alpha))]$ is the unique class in $\Pic_{\deg0}$ with coordinate
$\alpha$ under the identification of Theorem~\ref{thm:adams-pic} and
the $p$-adic logarithm.  A \emph{Picard-graded sphere of degree zero}
$S^\alpha_{\mathrm{Pic}}$ is any invertible $K(1)$-local spectrum whose
Picard class lies in $\Pic_{\deg0}$ and has coordinate $\alpha$; thus
\[
S^\alpha_{\mathrm{Pic}}\simeq F(u(\alpha)).
\]
The notation depends on the chosen Adams generator $m$ used to define
$F$, but not on the choice of section of the local-degree map.  We
retain the shorter terminology ``Picard-graded sphere'' with the
understanding that these definitions parametrize the zero-local-degree
slice, not all Picard classes.  With this notation, where $\wedge$ denotes
the $K(1)$-local smash product $\wedge_{K(1)}$,
\[
S^\alpha_{\mathrm{Pic}}\wedge S^\beta_{\mathrm{Pic}}
\simeq S^{\alpha+\beta}_{\mathrm{Pic}},
\qquad
S^0_{\mathrm{Pic}}\simeq S^0_{K(1)}.
\]
The symbol $S^\alpha_{\mathrm{Pic}}$ is not in general an ordinary
suspension: an ordinary suspension $\Sigma^nS^0_{K(1)}$ has local degree
$n\bmod 2p-2$, and it lies in $\Pic_{\deg0}$ only when
$n\equiv0\pmod{2p-2}$.  For $u=m^k$ one has
$F(m^k)=\Sigma^{2k}S^0_{K(1)}$, which lies in $\Pic_{\deg0}$ exactly
when $p-1\mid k$; these give the countable family of Picard-graded
spheres that are ordinary suspensions.
\end{definition}

\begin{remark}\label{rem:u-alpha}
The image of $\alpha\mapsto u(\alpha)$ is the subgroup $1+p\Z_p$, not
all of $\Z_p^\times$; the latter records all even-degree Picard
classes.  In particular $u(\alpha)=1$ if and only if $\alpha=0$, and
$u(-\alpha)=u(\alpha)^{-1}$.
\end{remark}

\begin{proposition}[Dependence on the Adams parameter]\label{prop:new-invariants}
For $j\in\Z$ and $u\notin\{m^i:i\in\Z\}$,
\[
\pi_{2j-1}(F(u))\cong\Z_p/(m^j-u),
\]
whereas
\[
\pi_{2j-1}(S^0_{K(1)})\cong\Z_p/(m^j-1)\quad(j\ne0),
\qquad
\pi_{-1}(S^0_{K(1)})\cong\Z_p.
\]
For $j\ne0$ there exists a unit
$u\in\Z_p^\times\setminus\{m^i:i\in\Z\}$ with
$v_p(m^j-u)\ne v_p(m^j-1)$, so the corresponding finite $p$-groups are
non-isomorphic (including cases where one is trivial).  For $j=0$, any
such unit gives a finite or trivial group $\Z_p/(1-u)$ in place of
$\pi_{-1}(S^0_{K(1)})\cong\Z_p$.
\end{proposition}

\begin{proof}
The formulas follow from Theorem~\ref{thm:fractional-stems} and
Corollary~\ref{cor:K1-sphere}.  If $p-1\nmid j$, then $v_p(m^j-1)=0$;
choose $u\equiv m^j\pmod p$ with $u\not\equiv m^j\pmod{p^2}$ and avoid
the countable set of powers of $m$, so $v_p(m^j-u)=1$.  If
$p-1\mid j$, choose $u\equiv m\pmod p$ and avoid the powers of $m$;
then $v_p(m^j-u)=0$ while $v_p(m^j-1)\ge1$.  For $j=0$ choosing
$u\equiv m\pmod p$ (and avoiding the powers of $m$) makes $1-u$ a unit,
so $\pi_{-1}(F(u))=0$ while
$\pi_{-1}(S^0_{K(1)})\cong\Z_p$.
\end{proof}

\begin{remark}\label{rem:correction-stems}
For $u\in\Z_p^\times$ the fiber $F(u)$ is generally not concentrated in
a single degree.  Indeed, if $u\equiv m^{j_0}\pmod p$, write
$m^{p-1}=1+pa$ with $a\in\Z_p^\times$, and write
$u=m^{j_0}(1+pc)$ for a (unique) $c\in\Z_p$; then for
$j=j_0+n(p-1)$,
\[
m^j-u\equiv m^{j_0}p(na-c)\pmod{p^2}.
\]
Choosing infinitely many $n\in\Z$ with $na\not\equiv c\pmod p$ gives
nonzero finite $p$-groups in infinitely many odd degrees.  Thus
invertibility of $F(u)$ does not force its homotopy groups to be
concentrated in one degree.
\end{remark}

\section{Open problems}\label{sec:open}

This section collects the questions that remain open after the formal and
computational results above.  Each problem is a direct continuation of the
main problem (Problem~\ref{prob:main}): the first asks for the general
obstruction and twist spaces, the second for coherent families of
representatives, and the last two for higher chromatic and equivariant
analogues.  The problems appear to be open based on the literature
available to us; known special cases are indicated and cited.  They are
not needed for the formal results above.

\begin{problem}\label{prob:twists-K1}
Compute the obstruction and twist data for homotopical fractional
suspensions for general topological abelian groups $G$ into $\Sp$ and
into $\Sp_{K(1)}$.
\begin{enumerate}
\item For $\Sp$, determine, for a general $G$, which homomorphisms in
$\Hom_{\mathbb Z}(\pi_0^{\mathrm{path}}(G),\mathbb Z)$ lift and compute
the fibers
\[
\Map_{\Sp}\bigl(\Sigma^\infty\operatorname{Sing}G,\,
\Sigma\mathrm{gl}_1(\bbS)\bigr)
\]
over the liftable classes.  For the discrete group $G=\mathbb Z$ the
$E_\infty$ mapping space has recently been classified by Yang
\cite{Yang}; his theorem shows in particular that every $E_\infty$-map
from $\mathbb Z$ to $\Pic(\Sp)$ has degree zero and identifies the
resulting mapping space up to homotopy with the corresponding
$\mathrm{gl}_1(\bbS)$-cohomology mapping space described in
\cite[Theorem~1.3]{Yang}.  The general group $G$ is not covered by this
computation.
\item For $\Sp_{K(1)}$, compute
\[
\Map_{\Sp_{K(1)}}\bigl(
L_{K(1)}\Sigma^\infty\operatorname{Sing}G,\,
L_{K(1)}\Sigma\mathrm{gl}_1(S^0_{K(1)})\bigr)
\]
and its obstruction map for general $G$.  In particular, the case
$G=T$ asks for the homotopy type of
$\Map_{\Sp}(H\Z,L_{K(1)}\mathrm{gl}_1(S^0_{K(1)}))$, which is not
determined by the strict degree criterion of
Theorem~\ref{thm:K1-degree}.
\end{enumerate}
\end{problem}

\begin{problem}\label{prob:stems}
Construct coherent continuous families of representatives for
Picard-graded objects.  For a single class one has the explicit
representative $S^\alpha_{\mathrm{Pic}}\simeq F(u(\alpha))$ with
$u(\alpha)=\exp(p\alpha)$, and its homotopy groups are given by
\[
\pi_n(S^\alpha_{\mathrm{Pic}})
\cong\pi_n\bigl(F(u(\alpha))\bigr)
\]
as in Theorem~\ref{thm:fractional-stems}.  The zero-degree mapping group
is separately computed by
\[
\lbrack S^\alpha_{\mathrm{Pic}},S^0_{K(1)}]
\cong\pi_0(S^{-\alpha}_{\mathrm{Pic}})
\cong\ker\bigl(1-u(-\alpha)\bigr),
\]
which is $\Z_p$ for $\alpha=0$ and $0$ for $\alpha\neq0$.  What is not
constructed by the pointwise Adams-fiber description is an object-level
continuous family over the profinite parameter $\alpha\in\Z_p$.  To make
this question precise one must first fix a topology-sensitive model.
Ordinary parametrized spectra modeled as local systems over the totally
disconnected space $\Z_p$ only see its underlying discrete set of points
and do not encode $p$-adic continuity.  Suitable models include, for
example, sheaves of spectra on the site of open (equivalently open
subgroup) subsets of $\Z_p$ for the $p$-adic topology, or an explicitly
specified $\infty$-category of condensed spectra.

In one of these models, the problem is to construct a fiberwise
invertible object $E$ over $\Z_p$, together with tensor-product
coherence data, such that:
\begin{enumerate}
\item for each $\alpha\in\Z_p$, the stalk or fiber $E_\alpha$ (depending
on the chosen model) represents the class $[F(u(\alpha))]$ in
$\pi_0\Pic(\Sp_{K(1)})$;
\item the multiplicative dependence
$u(\alpha)u(\beta)=u(\alpha+\beta)$ is realized coherently in the
chosen model, rather than only on pointwise homotopy classes.
\end{enumerate}
Determine the obstructions to producing such an object and describe the
resulting twists.  Here ``continuous'' is to be understood in the
selected sheaf-theoretic or condensed model, not merely as a pointwise
assignment of spectra.
\end{problem}

\begin{problem}\label{prob:higher}
Extend the strict degree analysis to higher chromatic heights.  For
$n\ge2$ the algebraic Picard group has been computed in \cite{BSSW}; for
odd $p$ it is finitely generated over $\Z_p$ of rank $2$ and has the form
\[
\Pic_{n,p}^{\mathrm{alg}}\cong
\Z_{n,p}\oplus\Z_p,
\qquad
\Z_{n,p}:=\varprojlim_k\Z/(p^k(2p^n-2)).
\]
At $p=2$ and $n>2$, with $\Z_{n,2}:=\varprojlim_k\Z/(2^k(2^{n+1}-2))$
(equivalently, the same formula $2p^n-2$ at $p=2$), one has
\[
\Pic_{n,2}^{\mathrm{alg}}\cong
\Z_{n,2}\oplus\Z_2\oplus(\Z/2)^{\oplus2},
\]
with one additional $\Z/2$ summand when $n=2$
\cite[Theorem~A]{BSSW}.  The comparison map
$\varepsilon\colon\pi_0\Pic(\Sp_{K(n)})\to\Pic_{n,p}^{\mathrm{alg}}$ is
surjective except possibly at $(n,p)=(2,2)$ \cite[Corollary~2.4.5]{BSSW},
and its exotic kernel is known in some low-height cases that have been
computed explicitly (for example, height $2$ at the prime $2$
\cite{BBG+}); for higher heights it remains a genuine problem.
Determine the exotic kernel and the topological Picard group
in the remaining cases, and then classify the continuous homomorphisms
from profinite completions into the resulting profinite component group
and compare them with the homotopical obstruction problem.
\end{problem}

\begin{problem}\label{prob:equivariant}
Develop the equivariant analogue for a finite group $H$: classify
homotopical fractional suspensions into the Picard space of genuine
$H$-equivariant spectra and compare them with the $RO(H)$-grading and
the equivariant slice filtration \cite{HHR}.  There is extensive
literature on the equivariant Picard group itself, including the general
description of Fausk--Lewis--May \cite{FLM}, the explicit computation
for cyclic groups by Angeltveit \cite{Angeltveit}, and the isotropy
separation description of Krause \cite{Krause}.  Those results concern
the group of invertible objects, not the mapping spaces
$\Map_{E_\infty}(\operatorname{Sing}A,\Pic(\Sp^H))$ or the obstruction
and twist spectra for a general topological abelian group $A$.  Even
for finite cyclic $H$, a classification of such fractional suspensions
is not supplied by the Picard-group computations alone; determining
these mapping spaces and their relation to slice filtration is the
equivariant problem.
\end{problem}

\section{Conclusion}\label{sec:conclusion}

This final section summarizes the answers to the main problem
(Problem~\ref{prob:main}) obtained in the paper and identifies the remaining
gaps.  The recognition principle reduces homotopical fractional suspensions
to maps into the Picard spectrum.  For the stable homotopy category this
gives the non-split fiber sequence
$\Sigma\mathrm{gl}_1(\bbS)\to\mathrm{pic}(\Sp)\to H\Z$, so a prescribed
degree class lifts only when its obstruction vanishes; over a liftable
class the twist space is a fiber over that class, equivalent to a
mapping space into $\Sigma\mathrm{gl}_1(\bbS)$.  The assignment
$n\mapsto S^n$ is not an $E_\infty$-section because of the braiding
sign on $(\Sigma\bbS)\wedge(\Sigma\bbS)$.

For a homotopically discrete Picard space with a profinite component
group, strict continuous fractional suspensions are continuous
homomorphisms from the profinite completion.  In the $K(1)$-local case
at an odd prime this gives the strict degree criterion for the procyclic
group $\Z_p\times\Z/(2p-2)$.  The Picard spectrum also recovers the
stable stems, while the Adams fibers provide a computable family of
$K(1)$-local spectra: $F(1)\simeq S^0_{K(1)}$, $F(m^k)\simeq
\Sigma^{2k}S^0_{K(1)}$, and, for $p>2$, the height-one identification
$\Z_p^\times\cong\Pic_{\mathrm{ev}}\subseteq\pi_0\Pic(\Sp_{K(1)})$ describes all even
invertible objects.  The remaining open problems concern coherent
continuous families and the calculation of the twist spaces.

\end{document}